\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\K}{\mathbb K}
\newtheorem{lemma}[theorem]{Lemma}\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Fix}{\operatorname{Fix}}

\title{Foundations of Equivariant Lifting Algebra:\\ Existence, Realization and Complexity}
\author{Hsi-Che Zhou}
\date{December 2026 --- Version 1}
\begin{document}\maketitle
\begin{abstract}
We introduce Equivariant Lifting Algebra (ELA), a framework for studying algebraic lifting under symmetry and computational resource constraints. Given a finite group $G$ and an equivariant exact sequence $0\to L\to M\xrightarrow{\pi}N\to0$ with a specified circuit interface, we associate to each invariant target $n\in N^G$ the lifting resource
\[
\Lambda_G(\pi,n)=\min_{\substack{m\in M^G\\\pi(m)=n}}C_G(m),
\]
with empty minimum infinity. The theory has three interconnected components: existence, effective realization, and complexity. We establish weighted-transfer and fixed-point geometric criteria for invariant lifting, together with a Brauer local-to-global criterion for suitable permutation modules in positive characteristic. We develop symmetry-preserving circuit transformations, including linearization, exact division, and finite-dimensional algebra simulation. In characteristic zero, universal preservation of polynomial ordinary circuit complexity by canonical coordinate descent on polynomial-degree families is equivalent to $\mathrm{VP}=\mathrm{VNP}$. In the structural symmetric circuit model, we exhibit lifting systems with
\[
\Lambda_G(\pi_n,t_n)=O(n^2),\qquad C_G(s_n(t_n))=2^{\Theta(n)},
\]
where $s_n$ is the canonical descent section. A counting reduction shows that polynomial-time uniform construction of certain symmetrizations admitting polynomial-size nonuniform circuits would imply $\mathrm{FP}=\#\mathrm P$. These results distinguish algebraic existence, effective realization, and resource optimality within a common framework.
\end{abstract}
\section{Introduction}
The central question is not merely whether an equation has a solution, but how its solutions change when symmetry and computational resources are imposed simultaneously. A quotient can admit an algebraic section without admitting an efficient implementation of that particular section. A local algebraic construction can be inexpensive without respecting the automorphisms of its input. An invariant solution can exist without an efficient uniform procedure for constructing it. ELA places these distinctions within a single framework.

The existence component determines the image of invariant source elements. The realization component transports algebraic operations to structural circuits. The complexity component studies the cost of selecting representatives of fibers, rather than assigning complexity to the quotient alone. Coordinate descent connects these components: compatible residues admit a canonical invariant representative, but the cost of that representative can be exponentially larger than the minimum cost in the same fiber. The modular results exhibit a different phenomenon, in which symmetry can obstruct existence itself.

We use established algebraic and computational results as ingredients rather than claiming that their individual statements originate here. The purpose of the framework is to make their interaction explicit. The following sections develop the three components and demonstrate their interaction in polynomial certificates and descent.

\section{Foundations}
Let $\pi:M\to N$ be a surjective equivariant linear map of $G$-modules, with kernel $L$. For a specified circuit interface and invariant target $n$, define $\Lambda(\pi,n)=\min\{C_G(m):m\in M^G,\pi(m)=n\}$, with empty minimum infinity. The fiber, when nonempty, is $m_0+L^G$. The connecting class in $H^1(G,L)$ represented by $g\mapsto gm-m$ vanishes exactly when an invariant lift exists: changing $m$ changes the cocycle by a coboundary. This is classical. Cost sublevel sets need not be linear spaces. An equivariant linear section $s$ of $\pi$ gives an idempotent $P=s\pi$ with kernel $L$; conversely such an equivariant idempotent determines a section. For an equivariant section the supremum of $C_G(Pm)$ over invariant inputs of cost at most $r$ equals the supremum of $C_G(s(n))$ over targets with $\Lambda(\pi,n)\le r$, by choosing a minimum-cost lift. Thus algebraic splitting and efficient splitting are distinct.

\section{Setting and transfer formulation}
Let $k$ be a field of characteristic $p>0$, $R=k[x_1,\ldots,x_n]$, and $G$ a finite group acting by variable permutations. Let $I$ be a finite $G$-set indexing axioms $F_i\in R$, with $gF_i=F_{gi}$. Put $S=R^G$. A linear certificate is $C=\sum_{i\in I}y_iD_i$ with $\sum_i F_iD_i=1$. It is invariant precisely when $D_{gi}=gD_i$. We distinguish this polynomial condition from structural symmetry of a computing circuit.
For $H\leq G$, write $\Tr_H^G(a)=\sum_{gH\in G/H}ga$ for $a\in R^H$. For orbit representatives $i$ let $H_i=G_i$ and define the ideal
\[
 J_F=\sum_{i\in I/G}\Tr_{H_i}^G(F_iR^{H_i})\subseteq S.
\]
Each summand is an $S$-submodule, so the sum is an ideal.
\begin{proposition}An invariant linear certificate exists if and only if $1\in J_F$.\end{proposition}
\begin{proof}Equivariance of the coefficients identifies a coefficient family on each orbit with an arbitrary $D_i\in R^{H_i}$. Its contribution to the certificate identity is exactly $\Tr_{H_i}^G(F_iD_i)$. Conversely each such transfer determines the coefficients on that orbit, independently of coset representatives.\end{proof}
Every invariant polynomial has a structurally symmetric circuit with unrestricted size: expand into monomials, use one product gate per monomial (with symmetric repeated factors implemented by powers), and sum with orbit-constant coefficients. This applies to $C$ with the joint variable permutation action. It does not provide a useful size bound.
\section{A fixed-point criterion}
For a subgroup $P\leq G$ let $I^P$ denote the fixed indices. Define
\[
 Z_P=\{a\in\Fix(P):F_i(a)=0\text{ for all }i\in I^P\}.
\]
\begin{theorem}\label{thm:fixed}Suppose $k$ is algebraically closed. The common zero locus in $k^n$ of $J_F$ is $\bigcup_{P}Z_P$, where $P$ ranges over all $p$-subgroups, including the trivial subgroup. Consequently an invariant linear certificate exists exactly when all $Z_P$ are empty.\end{theorem}
\begin{proof}If $a\in Z_P$, evaluate an invariant coefficient family at $a$. The summands $F_i(a)D_i(a)$ are constant on $P$-orbits of indices. Every non-singleton orbit has cardinality divisible by $p$; singleton contributions vanish by hypothesis. Thus every element of $J_F$ vanishes at $a$.
Conversely let $a$ be a common zero and let $K=G_a$, $P$ a Sylow $p$-subgroup of $K$. Suppose some $i\in I^P$ satisfies $F_i(a)\ne0$. Write $H=G_i$. On the finite orbit $Ga$ choose a polynomial $b$ taking value one on $Ha$ and zero elsewhere. Such a polynomial exists by the Chinese remainder theorem for distinct point ideals. The product $D=\prod_{h\in H}hb$ is $H$-invariant and has the same values on $Ga$. In evaluating $\Tr_H^G(F_iD)$ at $a$, the contributing cosets are exactly $gH$ with $g^{-1}a\in Ha$, equivalently $g\in KH$. There are $[K:K\cap H]$ such cosets and every contribution equals $F_i(a)$. Since $P\leq K\cap H$, this index is prime to $p$. The resulting value is nonzero, a contradiction. Thus $a\in Z_P$.
Finally $R$ is integral over $S$: each $f\in R$ satisfies the monic orbit polynomial $\prod_{g\in G}(T-gf)$. If $J_F$ is proper, lying-over gives a prime over a maximal ideal of $S$ containing $J_F$, and a maximal ideal of $R$ containing that prime. By the Nullstellensatz it corresponds to a common zero. The reverse implication is immediate.\end{proof}
\begin{corollary}For arbitrary $k$ of characteristic $p$, existence is equivalent to emptiness of the same fixed-point loci over an algebraic closure of $k$.\end{corollary}
\begin{proof}A certificate over the algebraic closure has finite degree. At that degree, its coefficient equations, including equivariance, form a finite linear system over $k$. Consistency over an extension implies consistency over $k$ by row reduction.\end{proof}
\section{Weighted double-coset formula}
For $H\leq G$ and $f\in R^H$, write $J_{H,f}=\Tr_H^G(fR^H)$. This is an ideal of $S$. For a geometric point $a$, let $U=G_a$.
\begin{proposition}The point $a$ is a common zero of $J_{H,f}$ if and only if
\[
 [U:U\cap gHg^{-1}](gf)(a)=0\qquad(g\in G).
\]
\end{proposition}
\begin{proof}Grouping cosets into $U$-orbits gives
\[
 \Tr_H^G(fb)(a)=\sum_{g\in U\backslash G/H}
 [U:U\cap gHg^{-1}](gf)(a)(gb)(a).
\]
Distinct double cosets correspond to distinct $H$-orbits of $g^{-1}a$ in $Ga$. Over the algebraic closure, interpolation followed by the product over $H$ constructs an invariant $b$ selecting any one such orbit. Thus each coefficient must vanish separately. Conversely their vanishing suffices. For a nonclosed base field the same conclusion follows by scalar extension: invariants commute with field extension, being kernels of linear maps, and transfer images commute with field extension as well.
\end{proof}
For $f=1$ this is the ordinary relative transfer criterion. The weighted formula extends the ordinary transfer calculation to the lifting setting. The geometric criterion determines the radical in general, not the ideal itself: for the trivial group and the single axiom $x^2$, the transfer ideal is $(x^2)$ whereas its radical is $(x)$.
\begin{corollary}Over an algebraically closed field, with $I_P=(x_i-x_{gi}:g\in P)+(F_j:j\in I^P)$, one has
\[
 \sqrt{J_F}=S\cap\bigcap_{P\text{ a }p\text{-subgroup}}\sqrt{I_P}.
\]
\end{corollary}
\begin{proof}The fixed-point theorem and the Nullstellensatz give the formula for $\sqrt{J_FR}$ in $R$. Integrality and lying-over give $\sqrt{J_FR}\cap S=\sqrt{J_F}$.
\end{proof}
\section{Boolean transfer ideals}
Let $B_i=x_i^2-x_i$ and take the natural permutation action on the Boolean axioms. Write $J_B$ for their weighted transfer ideal. A useful basis of $R$ consists of
\[
 m_{\epsilon,\alpha}=\prod_i x_i^{\epsilon_i}B_i^{\alpha_i},
 \qquad \epsilon_i\in\{0,1\},\quad\alpha_i\geq0.
\]
Indeed the univariate factors are monic with distinct degrees $2\alpha_i+\epsilon_i$; tensoring gives a triangular basis. The group permutes this basis. Define the defect set $D(m)=\{i:\alpha_i>0\}$ and the stabilizer $G_m$.
\begin{theorem}\label{thm:basis}An invariant polynomial belongs to $J_B$ if and only if every basis orbit with nonzero coefficient has a defect index whose $G_m$-orbit has cardinality prime to $p$.\end{theorem}
\begin{proof}The module of coefficient families has basis indexed by pairs $(i,u)$ with $u$ a basis monomial. The map $(i,u)\mapsto B_i u$ is equivariant and sends each basis element to a basis element of $R$. Invariants in a permutation module are spanned by orbit sums, also in characteristic $p$. The fiber over $m$ consists precisely of $(i,m/B_i)$ for $i\in D(m)$. For an orbit of pairs mapping to the orbit of $m$, the multiplicity of each target basis element is the cardinality of the corresponding $G_m$-orbit of defect indices. The image of that orbit sum is therefore this multiplicity times the target orbit sum. A target orbit sum lies in the image exactly when at least one multiplicity is nonzero in $k$.\end{proof}
\begin{theorem}\label{thm:radical}The Boolean transfer ideal is radical. More precisely,
\[
 J_B=S\cap\bigcap_{P\leq G,\ P\text{ a }p\text{-group}} L_P,
\]
where $L_P$ is generated in $R$ by $x_i-x_{gi}$ for $g\in P$ and by $B_i$ for $i\in[n]^P$.\end{theorem}
\begin{proof}Each $L_P$ is radical: identify variables on each $P$-orbit, then impose the squarefree equation $z^2-z=0$ on singleton orbits only. The quotient is a finite product of polynomial rings over $k$. The inclusion from left to right follows by grouping the certificate summands into $P$-orbits after restriction.
For the reverse inclusion, let $f\in S$ have a nonzero coefficient on a bad orbit from Theorem~\ref{thm:basis}, represented by $m$. Choose a Sylow $p$-subgroup $P$ of $G_m$. No defect index is fixed by $P$: if it were, its stabilizer in $G_m$ would contain $P$ and its orbit size would be prime to $p$. In the quotient by $L_P$, all non-singleton $P$-orbits of basis monomials cancel, because their restrictions coincide and their sizes are divisible by $p$. Among $P$-fixed basis monomials, those with a defect on a singleton variable vanish. The others have linearly independent restrictions. Indeed on a variable orbit of size $q$, the exponents $\epsilon,\alpha$ are constant and the restricted factor is $z^{q\epsilon}(z^2-z)^{q\alpha}$, with distinct leading degrees $q(2\alpha+\epsilon)$; on singleton orbits the surviving factors are $1,z$. Tensoring proves independence. The chosen $m$ survives with nonzero coefficient, so $f\notin L_P$. This proves the equality and radicality.\end{proof}
\section{Brauer quotients and the Boolean criterion}
Let $M=\bigoplus_i Re_i$ with the diagonal permutation action and $\partial(e_i)=B_i$, extended $R$-linearly. Then $J_B=\partial(M^G)$. For a $p$-subgroup $P$, define the Brauer quotient of a $kG$-module $N$ by
\[
 N(P)=N^P/\sum_{Q<P}\Tr_Q^P(N^Q).
\]
For a permutation basis, the fixed basis elements give a basis of this quotient: non-singleton orbit sums are transfers from proper stabilizers, while proper transfers have zero coefficient on fixed elements. This argument applies also to our infinite bases, since each vector has finite support. Equivariance induces $\partial_P:M(P)\to R(P)$.
\begin{theorem}[Permutation-basis lifting criterion]
Let $U,V$ be permutation modules over a field of characteristic $p$, with possibly infinite bases $X,Y$ and finite acting group $G$. Suppose an equivariant linear map $d:U\to V$ sends each basis element to a scalar multiple of a basis element or to zero. Then for $v\in V^G$,
\[
 v\in d(U^G)\quad\Longleftrightarrow\quad
 \operatorname{Br}_P(v)\in\operatorname{im}d_P\quad\text{for every }p\text{-subgroup }P\le G.
\]
\end{theorem}
\begin{proof}
Necessity is functoriality. For sufficiency, consider a basis element $y$ with nonzero coefficient in $v$ and let $P$ be a Sylow $p$-subgroup of $G_y$. The coefficient of $y$ survives in $\operatorname{Br}_P(v)$. Since fixed basis elements form bases of the Brauer quotients, the local condition implies that some $P$-fixed $x$ satisfies $d(x)=c y$ with $c\ne0$. Equivariance gives $G_x\le G_y$, and $P\le G_x$, so $[G_y:G_x]$ is prime to $p$. The orbit sum of $x$ maps to $c[G_y:G_x]$ times the orbit sum of $y$. Scaling this source orbit sum realizes the desired coefficient. Repeating for the finitely many nonzero target orbits constructs an invariant lift.
\end{proof}
\begin{corollary}For $f\in S$, membership in $J_B$ is equivalent to $\operatorname{Br}_P(f)\in\operatorname{im}\partial_P$ for every $p$-subgroup $P\le G$.\end{corollary}
\begin{proof}Apply the theorem to the Boolean basis and the indexed coefficient basis of Theorem~\ref{thm:basis}. The map sends $(i,u)$ to $B_i u$, a single basis element. Its Brauer image is spanned by fixed monomials with a fixed defect index.\end{proof}
The criterion follows from the classical permutation-basis property of Brauer quotients and orbit sums. It does not apply to arbitrary equivariant linear maps without the stated basis-map hypothesis, and supplies no circuit size bound.
\section{Adding an invariant Boolean consequence}
Let $E\in S\cap(B_1,\ldots,B_n)$ and consider the inconsistent system consisting of all Boolean axioms and $1-E$. Its transfer ideal is $J_B+(1-E)S$.
\begin{corollary}This system has an invariant linear certificate if and only if $E\in J_B$.\end{corollary}
\begin{proof}Sufficiency follows from $1=(1-E)+E$. For necessity extend to an algebraic closure. By Theorem~\ref{thm:fixed}, $1-E$ has no zero on any $Z_P$ for the Boolean axioms. Each such locus is a union of affine spaces obtained by fixing singleton orbit variables to zero or one. On each affine space a polynomial with no zeros is a nonzero constant (by the Nullstellensatz). Each component contains a Boolean point, where $E=0$. Hence $E$ vanishes on every component. The ideals $L_P$ are radical, so $E\in L_P$ over the algebraic closure and therefore over $k$ by faithful scalar extension. Apply Theorem~\ref{thm:radical}.\end{proof}

\section{Model and scope}
Let a finite group $G$ permute the input labels of a commutative arithmetic circuit over a field $\K$. We use simple directed acyclic graphs with unordered addition and multiplication inputs, constants fixed by the group, and count nodes, including inputs. A structural symmetry means that each group element extends to a label-compatible circuit automorphism. A joint circuit may have a permuted family of designated outputs. We do not require a chosen coherent lift: the group of compatible lifts projects onto $G$. Constructions below are functorial under these lifts. Separate circuits can be combined using the fiber product of their lift groups. Repeated operands, if needed, can be represented by distinct identity gates. We count wires separately when relevant.

For a family $F=(F_i)_{i\in I}$ of axioms, an IPS certificate is a circuit $C(X,Y)$ with $C(X,0)=0$ and $C(X,F(X))=1$. The linear fragment requires degree at most one in $Y$. The symmetric setting is motivated by \cite{sym}. The results below concern the model just specified; no claim of priority or of a general complexity lower bound is made.
\section{Degree-independent linearization}
\begin{theorem}
Over characteristic zero, a symmetric IPS circuit of size $s$ with a joint equivariant axiom circuit of size $a$ has a symmetric linear IPS circuit of size $O(a+s+\sum_g r_g^2)$, where $r_g$ is the fan-in of gate $g$. In particular the overhead is polynomial and independent of the degree of the original certificate.
\end{theorem}
\begin{proof}
At each gate $g$ let $u_g=f_g(X,F)$ and $v_g=f_g(X,0)$. Construct a homogeneous linear polynomial $L_g(X,Y)$ satisfying $L_g(X,F)=u_g-v_g$. Here the placeholder variables in $L_g$ are independent of the endpoint evaluations $u_g,v_g$, which belong to $\K[X]$. At inputs take $L_{y_i}=y_i$ and zero otherwise. At sums add the child linear forms. At a product with children indexed by $i=1,\dots,r$, set $h_i(t)=v_i+t(u_i-v_i)$ and define
\[
L_g=\int_0^1\sum_i L_i\prod_{j\ne i}h_j(t)\,dt.
\]
The integral is the formal linear functional sending $t^k$ to $1/(k+1)$. After substitution $Y=F$, the integrand is the derivative of $\prod_i h_i(t)$, proving the invariant. Its degree in $t$ is at most $r-1$. Choose $r$ distinct field elements $t_l$ and integrate the Lagrange basis to obtain constants $\lambda_l$. Then
\[
L_g=\sum_{l=1}^r\lambda_l\sum_i L_i\prod_{j\ne i}h_j(t_l).
\]
Each pair $(i,l)$ uses a constant number of unbounded fan-in gates, with $O(r^2)$ nodes and $O(r^3)$ wires overall. All choices of interpolation points depend only on fan-in. A lift maps the new gates by permuting child indices and fixing $l$; hence the construction is structural, not merely semantic. At the output $L_g(X,F)=1$ and $L_g(X,0)=0$.
\end{proof}
Writing $w$ for the number of wires, $\Delta$ for the maximum product fan-in (at least one), and $a,W_F$ for the axiom circuit size and wire count, the construction yields
\[
s'=O(s+\Delta w+a),\qquad w'=O(w+\Delta^2w+W_F).
\]
Indeed, the sums of squared and cubed product fan-ins are bounded by $\Delta w$ and $\Delta^2w$, respectively. With unbounded fan-in each local replacement has constant depth, giving depth $O(D_C+D_F+1)$, where $D_C,D_F$ denote the input circuit depths. The two endpoint evaluations can be shared globally. These estimates count field constants as unit-cost inputs and do not assert a bit-complexity bound.

For binary multiplication the formula reduces to $L_g=((u_2+v_2)L_1+(u_1+v_1)L_2)/2$. The same proof works in characteristic $p$ if every product fan-in is less than $p$. The theorem does not require expanding homogeneous components of the original circuit.
\section{A modular obstruction}
\begin{theorem}
Let $H$ act on a finite set $I$ with effective permutation group $K$. In characteristic $p>0$, there exist polynomial coefficients $B_i(v,\delta)$ forming an equivariant family such that
\[
\prod_{i\in I}(v_i+\delta_i)-\prod_{i\in I}v_i=\sum_{i\in I}\delta_i B_i
\]
if and only if $p\nmid |K|$.
\end{theorem}
\begin{proof}
For a nonempty subset $S\subseteq I$, the coefficient of $\prod_{i\in S}\delta_i\prod_{j\notin S}v_j$ on the right is the sum of contributions indexed by $i\in S$. Equivariance forces those contributions to be constant on each orbit of the set stabilizer $H_S$. If $p\mid |K|$, Cauchy's theorem supplies an element of order $p$ in $K$ with a cycle $S$ of length $p$. Its lift stabilizes $S$ and acts transitively on it. The coefficient is therefore zero, contradicting the coefficient one on the left. Conversely if $p\nmid |K|$, expand the left into subset monomials, choose one $H_S$-orbit in each representative subset, and distribute its monomial equally among the indices of that orbit. Transport this choice to all subsets in its orbit. Division by the orbit size is legal. Summing gives the required family.
\end{proof}
This is a universal polynomial existence criterion, not an efficient construction in the sufficient direction. Nor does failure of a local decomposition imply failure of every global transformation.
\begin{proposition}
In characteristic $p$, general symmetric IPS need not admit any symmetric linear IPS certificate (even for a cyclic action).
\end{proposition}
\begin{proof}
Take $p$ variables with cyclic permutation symmetry and axioms $x_i$ and $x_i-1$, with placeholders $y_i,z_i$. The product $\prod_i(y_i-z_i)$ is a symmetric certificate: each factor specializes to $1$, and the product vanishes at zero placeholders. A symmetric linear certificate would have equivariant coefficient families. On the diagonal $x_i=t$ each family is constant across indices, so substitution of the axioms yields zero in characteristic $p$, a contradiction.
\end{proof}
\section{Exact division by a fixed variable}
\begin{theorem}
Over an infinite field of arbitrary characteristic, if $t$ is fixed by the group and $f$ has an equivariant circuit of size $s$, then $(f(X,t)-f(X,0))/t$ has an equivariant circuit with $O(s+\sum_g r_g^2)$ nodes and $O(w+ s+\sum_g r_g^2)$ wires, where $s,w$ count the original nodes and wires and the sums range over product gates.
\end{theorem}
\begin{proof}
Maintain $v_g=f_g(X,0)$ and $q_g=(f_g-v_g)/t$. The input and sum rules are immediate. For a product gate form the auxiliary polynomial
\[
T(z)=\prod_{i=1}^r(v_i+zq_i).
\]
Then $q_g=\sum_{k=1}^r [z^k]T(z)t^{k-1}$. Evaluate $T$ at $r+1$ distinct constants and recover its coefficients by interpolation. The auxiliary powers of $t$ require at most $O(r)$ gates. The $r+1$ evaluations each use $O(r)$ nodes and wires, and the dense interpolation matrix uses $O(r^2)$ wires. The reconstruction uses $O(r)$ further wires. All evaluations are invariant under permutations of the children; the interpolation and reconstruction gates are fixed by the gate stabilizer. Transporting the construction along gate orbits gives the claimed structural symmetry and cost.
\end{proof}
\section{Exact division by a polynomial}
\begin{theorem}
Let $h,g$ be invariant polynomials with joint structurally symmetric circuits of total size $s$, where $h(0)\ne0$, $d=\deg h$, and $h\mid g$. Over an infinite field, $g/h$ has a structurally symmetric circuit of size polynomial in $s+d$, independent of the degree of $g/h$.
\end{theorem}
\begin{proof}
Normalize $h(0)=1$ by scaling both inputs. The constant case is immediate. Introduce a fixed variable $t$ and the monic polynomial $H=t^dh(X/t)$. Its coefficients can be computed by evaluating $h(zX)$ at $d+1$ distinct scalars and interpolating. For each gate $v$ of the circuit for $g$, choose its formal degree $D_v$ (constants zero, variables one, maximum at sums and sum at products). Homogenize to $\widehat g_v=t^{D_v}g_v(X/t)$ by padding sum inputs with powers of $t$. Formal degrees have polynomial bit length in $s$; powers can be computed by repeated squaring. These choices depend only on structural gate data.

Maintain $\widehat g_v=HQ_v+R_v$ with $\deg_t R_v<d$. At inputs use monic division of the degree-at-most-one polynomial. At sums first multiply child quotients and remainders by their padding powers. Large padding powers are handled as additional product gates in the homogenized circuit, so no high-degree remainder division is required at a sum gate itself. At a product form
\[
T(z)=\prod_{i=1}^r(R_i+zQ_i)=\sum_{k=0}^r T_kz^k.
\]
Interpolation recovers all $T_k$. The constant coefficient $T_0=\prod_iR_i$ has $t$-degree at most $r(d-1)$. Recover its coefficients by evaluating in $t$ and interpolating, then perform monic long division $T_0=HU+V$. Set
\[
Q_v=U+\sum_{k=1}^r H^{k-1}T_k,\qquad R_v=V.
\]
The remainder has degree less than $d$, and the invariant follows by substitution $z=H$. Each step has polynomial overhead: coefficient extraction uses copies of the remainder circuits, which must be shared carefully. Specifically maintain each $R_v$ as a coefficient vector of length $d$; evaluations of child remainders are formed directly from these vectors, rather than copying their ancestor circuits. Monic long division uses only polynomially many coefficient operations. Thus no recursive duplication occurs. The product construction is symmetric in its children, and all coefficient indices are fixed under lifts. At the output $H$ divides $\widehat g$ since $\deg g=\deg h+\deg(g/h)$ for nonzero $g$; the zero case is immediate. Hence the remainder vanishes and $Q(1)=g/h$.
\end{proof}
The proof requires a field with enough interpolation points. The ordinary quotient-degree-independent bound and the monic quotient/remainder recursion are due to Dutta, Jindal, Pandey and Sinhababu \cite{division}; see their Lemma 17. Our claim concerns the structural equivariance of the transformation, not priority for ordinary exact division.
\begin{corollary}
The same polynomial bound holds if, instead of $h(0)\ne0$, there exists a group-fixed vector $v$ with $h_d(v)\ne0$, where $h_d$ is the highest homogeneous component of $h$.
\end{corollary}
\begin{proof}
Substitute $X+tv$ for $X$ in both circuits, with $t$ fixed by the group. The divisor has leading coefficient $h_d(v)$ in $t$. Scale both inputs by its inverse and apply the monic quotient/remainder construction above directly, without homogenization. Specializing $t=0$ recovers the desired quotient. The substitution commutes with every group action, and costs only polynomially many gates.
\end{proof}
 Passing to an extension field does not by itself establish a small circuit over the original finite field.
\section{Restricted finite-field results}
\begin{proposition}
For fixed-variable division over any field, let $b$ be the maximum size of a child orbit under a gate stabilizer in the group of compatible lifts. For a simple DAG with $s$ nodes, the quotient circuit has $O(s^2 2^b)$ nodes and $O(s^3 2^b)$ wires.
\end{proposition}
\begin{proof}
For a child orbit $O$, expand
\[
Q_O=\sum_{\emptyset\ne S\subseteq O}t^{|S|-1}\prod_{i\in S}q_i\prod_{j\in O\setminus S}v_j.
\]
This is invariant under permutations induced on $O$. Put $U_O=\prod_{i\in O}(v_i+tq_i)$ and $V_O=\prod_{i\in O}v_i$. Order the orbits at a representative gate and transport the order along its orbit. This is well-defined since the stabilizer fixes each child orbit setwise. The quotient is the sum over orbit indices $a$ of $Q_{O_a}\prod_{c<a}U_{O_c}\prod_{c>a}V_{O_c}$. At a gate of fan-in $r$, there are at most $r$ child orbits. Subset expansion uses $O(r2^b)$ nodes and $O(rb2^b)$ wires; the telescoping products use $O(r)$ nodes and $O(r^2)$ wires. Shared powers of $t$ can be constructed with $O(r)$ nodes and wires. Since $r\le s$ and the sum of fan-ins is at most $s^2$, these estimates imply the stated bounds.
\end{proof}
In particular logarithmic child-orbit size suffices for polynomial overhead. For binary multiplication the identity $q_g=v_1q_2+v_2q_1+tq_1q_2$ works in every characteristic.

For characteristic $p$, a fixed-variable residue decomposition $f(t)=\sum_{j=0}^{p-1}t^j f_j(t^p)$ can be propagated through binary gates using
\[
(ab)_r(u)=\sum_{i+j\equiv r\ (\mathrm{mod}\ p)}u^{\lfloor(i+j)/p\rfloor}a_i(u)b_j(u).
\]
This gives $O(p^2s)$ overhead for binary circuits, but does not establish an unbounded fan-in transformation. The obstruction is efficient symmetric multiplication in the rank-$p$ algebra $\K[u][z]/(z^p-u)$.
\section{Further consequences and limits}
For independent variables $T_i$ permuted by the group, assume $P$ is invariant and let $Z_i$ set $T_i=0$ and $N=\sum_i(1-Z_i)$. On a monomial $N$ acts by its support size. In characteristic $p$, if every monomial of $P$ has support size nonzero modulo $p$, put $R=N^{p-2}P$. Then $P=\sum_i(R-Z_iR)$, giving equivariant coefficients $(R-Z_iR)/T_i$. Over infinite fields fixed-variable division applies to the stabilizer of $i$, and the family can be assembled by transport. For fixed $p$ the cost is polynomial, using at most polynomially many specialized copies. This is a sufficient condition only.

Finally, a Laurent-polynomial family of linear certificates with residual $1+O(\epsilon)$ can be made exact by taking the constant Laurent coefficient. If exponents lie in $[-K,D]$, interpolation at $K+D+1$ nonzero field elements gives overhead polynomial in $s+K+D$ over infinite fields. The exponent range can be exponential in circuit size, so this is not a polynomial simulation of unrestricted border certificates.
\section{A local-to-global calculus for circuit transformations}
The following formulation separates the algebraic operation from its implementation. Let $\widetilde G$ be the group of compatible lifts of the original circuit. At a gate $v$, let $H_v$ be its stabilizer. A replacement gadget has named input and output ports, and may compute a vector of coordinates rather than a scalar.
\begin{theorem}[Local replacement]
Suppose that for each gate orbit a representative has a replacement gadget carrying an $H_v$-action compatible with its ports, and that the gadgets implement the desired recursive operation. Then the transformed circuit is structurally equivariant. Its size and wire count are bounded by the sum of the corresponding gadget costs, including port connections.
\end{theorem}
\begin{proof}
For a representative $v$ with gadget $D_v$, take the induced graph $\widetilde G\times_{H_v}D_v$, identifying $(gh,z)$ with $(g,hz)$. The ports identify equivariantly with the original incidences and their coordinate labels. Connect the induced gadgets along these incidences. A topological ordering of the original graph, refined within each gadget, proves acyclicity. Left multiplication acts on the induced graph and respects all connections. Its projection onto the original input permutation group is surjective. There is one gadget per original gate, giving the cost assertion.
\end{proof}
This is an application of classical induction of group actions. It is sufficient, not necessary: a global construction may avoid the chosen recursive operation entirely.

\section{Finite algebra simulation and jets}
Let $A$ be a commutative unital $\K$-algebra of dimension $D$ with a fixed basis. Coordinate labels are fixed under the input permutation group. The task is to evaluate a scalar circuit on $A$-valued inputs, returning all coordinates jointly.
\begin{theorem}[Finite algebra simulation]
For a product of $r\geq 1$ inputs in $A$, a fully input-permutation-equivariant coordinate gadget exists with the following wire bounds (and hence node bounds, including input coordinates):
\begin{enumerate}
\item $O(r^2D^3)$ if $1,\ldots,r$ are invertible in $\K$;
\item $O(rD\binom{r+D-1}{D-1})$ over an infinite field;
\item $O(r^2D^2)$ over an infinite field if $A$ is a direct product of monogenic algebras.
\end{enumerate}
Consequently each bound extends gatewise to a structurally equivariant circuit, with additive costs over gates and the input coordinate representation.
\end{theorem}
\begin{proof}
For (1), compute $p_j=\sum_i a_i^j$ for $1\le j\le r$, using the multiplication structure constants of $A$. Newton's identities give $E_0=1$ and $kE_k=\sum_{j=1}^k(-1)^{j-1}E_{k-j}p_j$. These identities hold over commutative rings, and the assumed inverses give $E_r=\prod_i a_i$. There are $O(r^2)$ binary coordinate multiplications, each costing $O(D^3)$ wires. All child labels are permuted, whereas the recurrence indices are fixed.

For (2), write $a_i=\sum_j a_{ij}e_j$ and form $P(T)=\prod_i\sum_j a_{ij}T_j$. Evaluation functionals span the dual of the homogeneous degree-$r$ space over an infinite field, since a polynomial vanishing everywhere is zero. Choose a basis of $N=\binom{r+D-1}{D-1}$ evaluations. The linear map sending $T^\alpha$ to $e^\alpha$ therefore factors through these evaluations. Each evaluation costs $O(rD)$ wires and the output reconstruction costs $O(DN)$. All product gates are unordered.

For (3), in a component $\K[t]/(h)$ of dimension $d$, represent each input by its polynomial of degree less than $d$. Evaluate the product at $r(d-1)+1$ distinct scalars and reconstruct its residue modulo $h$ by a fixed linear map. This costs $O(r^2d^2)$ wires. Summing over components and adding the linear coordinate changes, costing $O(rD^2)$, proves the claim. Apply local replacement to each construction.
\end{proof}
\begin{corollary}[Truncation]
Over an infinite field of arbitrary characteristic, the first $d+1$ homogeneous components of a structurally symmetric circuit admit a joint structurally symmetric circuit of size polynomial in the original size and $d$, independent of its formal degree.
\end{corollary}
\begin{proof}
Evaluate the circuit at $tX$ in $A=\K[t]/(t^{d+1})$ using the third construction. The resulting coordinates are exactly the homogeneous components. For $d=1$ the direct square-zero rule works over every field.
\end{proof}
\begin{proposition}[Split nilpotent algebras]
Suppose $A=\K\oplus\mathfrak m$ with $\mathfrak m^\nu=0$. Over any field a symmetric product gadget has wire cost
\[
 O\left(rD+(r+D)\sum_{k=0}^{\min(r,\nu-1)}\binom rk(D-1)^k\right),
\]
where the term for $k=0$ is one.
\end{proposition}
\begin{proof}
Write $a_i=c_i+\sum_j u_{ij}e_j$ in a basis of $\mathfrak m$. Expand over subsets $S$ of size less than $\nu$ and assignments $\phi:S\to[D-1]$. Each term is the scalar product $\prod_{i\notin S}c_i\prod_{i\in S}u_{i,\phi(i)}$ multiplied by the fixed coordinate vector of $\prod_{i\in S}e_{\phi(i)}$. Larger subsets vanish. Permuting inputs permutes these terms and preserves their constant vectors. Counting scalar product wires and output reconstruction gives the bound.
\end{proof}
For $\mathfrak m^2=0$, the formula is simply $\prod_i c_i+\sum_i u_i\prod_{j\ne i}c_j$, with $O(rD)$ nodes and $O(r^2+rD)$ wires in the split basis, sharing the scalar complementary products across all nilpotent coordinates. This includes first-order automatic differentiation. For a scalar invariant polynomial $F(X,z)$ with $z$ fixed, $F(0,a)=0$ and $F_z(0,a)\ne0$, the unique formal root with constant term $a$ can also be computed through degree $d$ with polynomial overhead over an infinite field: work in the truncated degree algebra, iterate $z\mapsto z-F/F_z$, and invert a unit $c+u$ by $c^{-1}\sum_{j=0}^d(-u/c)^j$. The error order doubles by the polynomial Taylor identity, so $O(\log(d+1))$ iterations suffice. To implement $F_z$, first evaluate the circuit for $F$ in the dual-number algebra $\K[\epsilon]/(\epsilon^2)$ with $z$ replaced by $z+\epsilon$. Its $\epsilon$ coordinate is $F_z$ in every characteristic, by the polynomial binomial identity. The square-zero construction preserves structural symmetry because $z$ and $\epsilon$ are fixed. Next evaluate both resulting circuits in the truncated degree algebra, sharing the current iterate at every occurrence of $z$. The inverse formula can be implemented using successive powers and a sum of $d+1$ terms; no division by a nonconstant polynomial is required. Each Newton step therefore adds polynomially many gates and wires without duplicating the earlier iterates. This assertion concerns truncation, not exact extraction of an arbitrary algebraic root.

\section{Orbit lifting and compression}
Let $\pi:M\to N$ be a surjective map of $G$-modules. For $n\in N^G$, the classical connecting homomorphism sends $n$ to the class of $g\mapsto gm-m$ in $H^1(G,\ker\pi)$, for any lift $m$. The class vanishes exactly when an invariant lift exists: a coboundary $g\ell-\ell$ can be removed by replacing $m$ with $m-\ell$. This is an existence criterion, not a complexity bound.
\begin{proposition}[Orbit assembly]
Suppose $n=\sum_{\alpha\in\Omega}n_\alpha$ for a finite $G$-set $\Omega$, with $gn_\alpha=n_{g\alpha}$. If each representative admits a $G_\alpha$-fixed lift $m_\alpha$, then $\sum_{\alpha\in\Omega/G}\sum_{gG_\alpha}gm_\alpha$ is an invariant lift. For polynomial coordinate modules with permuted labels, if the representative lifts have structural circuits of costs $s_\alpha$ including interfaces, the induced construction costs $O(\sum_\alpha[G:G_\alpha]s_\alpha)$, using the corresponding node or wire measure.
\end{proposition}
\begin{proof}
The inner sum is independent of representatives and invariant. Applying $\pi$ yields exactly the orbit sum of $n_\alpha$. Induce the representative circuits along their compatible lift groups (equivalently, transport copies along cosets and allow all compatible internal lifts), then sum their coordinate outputs. No division is used.
\end{proof}
In particular a fixed lift under $H\le G$ of an invariant target can be averaged over cosets if $[G:H]$ is invertible. In characteristic $p$, a Sylow $p$-subgroup suffices for existence by this argument, but its index need not be small.
\begin{theorem}[Monomial orbit criterion]
Let $G$ permute variables and an indexed family of monomials $m_i$. An invariant polynomial $f$ admits an equivariant representation $f=\sum_i m_iD_i$ exactly when, for every monomial $u$ of nonzero coefficient in $f$, the stabilizer of $u$ has an orbit of invertible cardinality on $\{i:m_i\mid u\}$.
\end{theorem}
\begin{proof}
Compare the coefficient of $u$. Contributions $[u/m_i]D_i$ are constant on stabilizer orbits. Their sum can be nonzero only if an orbit cardinality is nonzero in the field. Conversely assign the coefficient divided by such a cardinality to each index of one such orbit, and zero elsewhere. Multiply each assigned scalar by $u/m_i$, then transport along the orbit of $u$. Sum over representatives. This constructs the required family. The explicit construction is polynomial in the expanded monomial representation, not necessarily in circuit size.
\end{proof}
The modular product-difference theorem is the specialization to generators $\delta_i$ and monomials indexed by nonempty subsets. This also connects the computational framework to relative transfer ideals, whose geometric properties were established in the fixed-point section above.

\begin{theorem}[Finite-state compression]
Let $a_{ij}$ be independent variables with $1\le i\le n$, $1\le j\le q$. For arbitrary weights $c_h$ indexed by histograms $h\in\mathbb N^q$, $|h|=n$, the polynomial
\[
 F_c=\sum_{\sigma\in[q]^n}c_{h(\sigma)}\prod_i a_{i,\sigma_i}
\]
has a structurally row-symmetric circuit with $O(nq\binom{n+q-1}{q-1})$ wires over an infinite field. Fixed numbers of marked row positions admit joint equivariant output circuits with polynomial overhead for fixed $q$.
\end{theorem}
\begin{proof}
Apply the evaluation basis argument to $P(T)=\prod_i\sum_j a_{ij}T_j$ and the functional $T^h\mapsto c_h$. Each evaluation is a symmetric product of linear forms. For marked rows, use the same construction on the complement of the marked tuple, allowing separate factors and weights for marked states. There are at most $n^k$ ordered tuples of $k$ distinct marked rows, and transporting the gadgets gives a joint equivariant circuit. This is polynomial for fixed $k,q$.
\end{proof}
This compresses exponentially many configurations, but does not cover arbitrary constraints. For example, extracting $[T_1\cdots T_n]$ from $\prod_i\sum_j x_{ij}T_j$ gives the permanent, where the state count grows with $n$. The displayed upper bound is then exponential; this is not a permanent lower bound.

\section{Exact limits of scalar evaluation compression}
Let $V=\K[T_1,\ldots,T_q]_n$ and $I_n=\{f\in V:f(t)=0\ \forall t\in\K^q\}$. A scalar evaluation representation means specifically a linear combination of products $\prod_i\sum_j a_{ij}t_j$ with $t\in\K^q$.
\begin{theorem}[Dual criterion]
For $\ell\in V^*$, the polynomial $\ell(P)$ admits a scalar evaluation representation if and only if $\ell\in I_n^\perp$.
\end{theorem}
\begin{proof}
The annihilator of the span of evaluations is exactly $I_n$. Finite-dimensional duality gives the result because $\ell\mapsto\ell(P)$ is injective: distinct histogram coefficients have disjoint nonempty monomial supports.
\end{proof}
For $\K=\mathbb F_Q$ and $q=2$, $n\ge1$, the dimension of the evaluation span is $\min(n+1,Q+1)$. Indeed the vanishing forms are precisely multiples of $T_1^QT_2-T_1T_2^Q$: vanishing at each projective point forces divisibility by its corresponding linear factor, and the distinct factors are coprime. In degree $Q+1$ the functional $[T_1^QT_2]$ does not annihilate this form. Yet its associated polynomial $\sum_i a_{i2}\prod_{j\ne i}a_{j1}$ has $O(Q)$ symmetric gates and $O(Q^2)$ wires. Thus failure of scalar evaluation is not failure of structural symmetric computation. This also explains why extending the field for interpolation does not automatically solve the original-field simulation problem.

\section{Coordinate descent and canonicalization}
Let $R=K[x_1,\ldots,x_n]$ (additional coefficient variables are allowed) and $I_i=(x_j:j\in S_i)$ for nonempty coordinate sets $S_i$. Write $E_i$ for substitution of zero for those coordinates. The commuting idempotents give
\[P=1-\prod_i(1-E_i)=\sum_{\emptyset\ne J}(-1)^{|J|+1}E_{\cup_{i\in J}S_i}.\]
On each monomial this retains it exactly when it survives at least one restriction. Hence $P$ is a projection with kernel $\cap_i I_i$, and is equivariant under permutations preserving the family. Compatible local residues glue: for each monomial surviving some restriction, choose its coefficient from any restriction where it survives; pairwise compatibility ensures independence. This is a special case of distributive-lattice descent \cite{maszczyk}.
\begin{theorem}[Ordinary complexity of canonical descent]
Over a characteristic-zero field, universal polynomial-size preservation by $P$ on polynomial-size, polynomial-degree families with polynomially described coordinate ideal families is equivalent to $\mathrm{VP}=\mathrm{VNP}$.
\end{theorem}
\begin{proof}
For singleton ideals and $f=\prod_{i=1}^n\sum_j a_{ij}x_j$, the terms of $(1-P)f$ correspond precisely to bijections, so $(1-P)f=\operatorname{per}(A)\prod_jx_j$. Setting all $x_j=1$ recovers the permanent. Valiant completeness \cite{valiant} gives necessity (under polynomial-size projections). Conversely, for Boolean $b\in\{0,1\}^m$ put $y_j=x_j\prod_{i:j\in S_i}(1-b_i)$ and $w(b)=-\prod_i(1-2b_i)(1-\prod_i(1-b_i))$. Then $Pf=\sum_b w(b)f(y)$, a VNP representation of polynomial degree and witness size. Here the witness polynomial has degree at most $2m+ (m+1)\deg f$ and polynomial circuit size, since each substitution uses at most $m$ factors. The output degree is at most $\deg f$. Unbounded fan-in circuits of polynomial node count can be converted to binary circuits with polynomial overhead because the DAG is simple. The assumed equality gives the result.
\end{proof}
\begin{lemma}[Symmetric specialization and input normalization]
Let a structural circuit with $s$ nodes and $w$ wires have a fixed output, and specialize a group-stable set of variables to constants constant on their orbits. The resulting polynomial admits a circuit in the model of \cite[Definitions 3.6--3.7]{dw}, with at most $O(s+w)$ nodes and wires, provided the remaining input action is faithful (or one passes to its image).
\end{lemma}
\begin{proof}
Introduce one input node per remaining variable label and one constant node per scalar label used. Replace every old input node by a distinct unary addition gate fed by its corresponding new input node. For a specialized variable use the constant node of its assigned value instead. Keep the old internal nodes and all old wires, with the old input endpoints now interpreted as unary gates. This preserves multiplicities without parallel wires. Every compatible automorphism acts on the retained nodes as before, on new variable nodes by their labels, and fixes each new constant node individually. The new wires are preserved because the specialization is constant on orbits. Unary addition is the one-input sum; if desired it can be replaced by addition of a shared zero input. Empty sums and products, if present, can be replaced by unary gates fed by zero and one respectively. The output remains fixed. The number of new input nodes is at most the number of old inputs plus two, and the number of new wires is linear in the number of old inputs. This proves the claimed bound. In particular, for a simple DAG the resulting node count is polynomial in $s$.
\end{proof}
\begin{theorem}[Canonicalization gap]
Over a characteristic-zero field there are invariant targets with $O(n^2)$ lift cost but canonical representative cost $2^{\Theta(n)}$ in the structural symmetric model, both for total node count and, separately, for total node-plus-wire count.
\end{theorem}
\begin{proof}
Use the preceding $f$ and target $(f\bmod I_j)_j$, with $S_n\times S_n$ acting on matrix rows and columns and the column group on $x$. The input circuit is structurally symmetric and uses $O(n^2)$ nodes and wires. Its canonical representative is $Pf$. If a structural circuit for $Pf$ has $s$ nodes, combine it with the circuit for $f$ and subtract, sharing input labels via the normalization construction if necessary. Specialize all $x_j$ to one. The lemma yields a matrix-symmetric circuit for the permanent with $O((s+n^2)^2)$ nodes, since the original simple DAG has at most quadratically many wires. The exponential lower bound of Dawar and Wilsenach \cite{dw} therefore forces $s=2^{\Omega(n)}$. The inclusion-exclusion circuit gives $O(2^n n^2)$ nodes and wires, with copies indexed by nonempty subsets and specialization implemented by the same lemma. The same bounds hold for node-plus-wire count: the lower bound follows from the node lower bound and the upper bound counts both resources. The result does not lower-bound arbitrary legal lifts, since $f$ itself is inexpensive.
\end{proof}
\section{Uniform construction versus existence}
\begin{theorem}
For finite simple graphs of maximum degree five, Reynolds symmetrization of $F_\Gamma=\prod_{ij\in E}(1-\sum_{a=1}^3z_{ia}z_{ja})$ has polynomial-size structural symmetric circuits over $\mathbb Q$. A deterministic polynomial-time algorithm outputting explicitly encoded division-free circuits with binary-encoded rational constants for these symmetrizations would imply $\mathrm{FP}=\#\mathrm P$.
\end{theorem}
\begin{proof}
Let $n$ be the number of vertices. There are at most $q=\binom83=56$ local monomial types $A_a$ of degree at most five. The symmetric polynomial is a linear functional of $\prod_i\sum_a t_a A_a(z_i)$, since coefficients are constant on type histograms. Evaluation spans the dual of homogeneous degree $n$ forms over an infinite field, so $\binom{n+55}{55}$ evaluations suffice, giving $O(n^{56})$ gates and wires. For one-hot color vectors, $F_\Gamma$ indicates proper three-colorings. The total count is the sum of the symmetrized polynomial evaluated on each color histogram, weighted by its multinomial coefficient. There are $O(n^2)$ histograms. The interpolation coefficients are nonuniform rational constants; no polynomial bit-size bound on these coefficients is asserted. Evaluate modulo primes exceeding $n$ and avoiding all denominators in the output circuit. If the output encoding has length $B$, at most $B$ distinct primes divide its denominators. Choose $n+1$ distinct admissible primes greater than $\max(n,3)$, whose product exceeds $3^n$. Each modular circuit evaluation uses polynomial time in $B$ and the prime bit length. The Chinese remainder theorem reconstructs the unique count in $[0,3^n]$. Such primes can be found by enumeration up to a polynomial bound using the prime number theorem. General three-coloring counting reduces to degree five: split each vertex into a chain of copies, one incident edge per copy, joining consecutive copies by a $K_4$ minus an edge whose nonadjacent endpoints are the copies. This forces equal colors and contributes exactly two extensions per gadget. Divide the resulting count by the corresponding power of two. Invoke classical counting three-coloring hardness \cite{dg}. Thus every counting problem in $\#\mathrm P$ is polynomial-time computable (the notation $\mathrm{FP}=\#\mathrm P$ here concerns nonnegative integer-valued functions).
\end{proof}
For the coinvariant quotient $V\to V_G$, the invariant lift is unique in characteristic zero and is Reynolds symmetrization. Thus the theorem is a lifting construction hardness result, not a nonuniform circuit lower bound. The target is encoded by its original circuit representative.
\section{Synthesis and limitations}
The preceding results give three complementary tests on an equivariant lifting system: whether its invariant fiber is nonempty, whether its algebraic constructions can be realized structurally, and whether selecting a representative is resource efficient. The canonicalization gap shows why these tests cannot be identified with one another. The permanent lower bound is transferred using the explicit specialization and input normalization lemma; counting hardness and distributive descent use the cited classical results. The three complexity statements have different quantifiers: the ordinary projection equivalence concerns all polynomial-degree families; the structural gap concerns one explicit family and only its canonical representative; the uniform hardness concerns algorithms constructing circuits from encoded graphs, not the existence of small circuits. None implies an ordinary permanent lower bound or a lower bound for all lifts. No general lower bound for arbitrary symmetric IPS lifts is claimed. The manuscript received substantial generative AI assistance; The author is responsible for verifying the arguments and the accuracy of the manuscript.

\begin{thebibliography}{9}
\bibitem{sym} A. Dawar, E. Gr\"adel, T. Kullmann and B. Pago. Symmetric Proofs in the Ideal Proof System. MFCS 2025. \url{https://arxiv.org/abs/2504.16820}.
\bibitem{division} P. Dutta, G. Jindal, A. Pandey and A. Sinhababu. Arithmetic Circuit Complexity of Division and Truncation. CCC 2021. \url{https://doi.org/10.4230/LIPIcs.CCC.2021.25}.
\bibitem{dw} A. Dawar and G. Wilsenach. Symmetric Arithmetic Circuits. Theory of Computing 21(14), 1--32 (2025). \url{https://doi.org/10.4086/toc.2025.v021a014}.
\bibitem{valiant} L. G. Valiant. Completeness classes in algebra. STOC 1979.
\bibitem{maszczyk} T. Maszczyk. Distributive lattices and cohomology. arXiv:0811.3997, 2008. \url{https://arxiv.org/abs/0811.3997}.
\bibitem{dg} M. Dyer and C. Greenhill. The complexity of counting graph homomorphisms. Random Structures \& Algorithms 17, 260--289 (2000).
\end{thebibliography}
\end{document}